\documentclass[11pt]{article}
\usepackage{amsmath,amssymb}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newenvironment{proof}{\par\smallskip\noindent\textit{Proof.} }{\hfill$\square$\par\smallskip}
\newcommand{\HH}{\mathcal H}
\newcommand{\PP}{\mathbb P}

\title{Near-diagonal sums and repeated gaps between consecutive primes}
\author{Hugejile Liang\\{\small Independent Researcher}\\{\small Building 3, Xingqi Center, No. 3 Haitai Fazhan 6th Road}\\{\small Huayuan Industrial Area (outside the Outer Ring Road), Binhai High-tech Zone}\\{\small Tianjin, China}\\{\small ORCID: 0009-0005-4519-0367}\\{\small\texttt{583314928@qq.com}}}\date{}
\begin{document}
\maketitle
\begin{abstract}
We count sums of two elements of a dense subset of a sifted set when their separation is bounded. We determine the orders of magnitude of all fixed positive integral moments and an inverse bound at the scale where the sums first occupy a positive proportion of the range. For consecutive prime pairs we construct a family of logarithmically many gaps of logarithmic size. For any selection of these gaps the transition width is the fourth power of the logarithm of the scale divided by the number of selected gaps. The same order holds for the sum of the lower primes and the sum of opposite corners. The family depends on the scale. Prescribing gap two would require a separate lower bound for twin primes.
\end{abstract}
{\small\noindent\textit{2020 Mathematics Subject Classification.} 11N36, 11P32.\par
\noindent\textit{Keywords.} upper-bound sieve, Goldbach primes, moments, consecutive gaps.\par
\noindent\textit{Short title.} Near-diagonal prime sums.\par}
\section{The counting problem}
Two consecutive prime pairs $a,a+d$ and $b,b+d$ have lower sum $a+b$ and opposite-corner sum $a+b+d$. We count each sum separately. The following distinctions govern the results, with $L=\log X$.
\begin{center}\begin{tabular}{lll}\hline
Gap choice & Window & Input\\\hline
Prescribed two & $L^4$ & twin-base lower bound\\
One $d_X\le246$ & $L^{100}$ & sufficient via Polymath\\
$J$ selected logarithmic gaps & $L^4/J$ & Corollary~\ref{many}\\\hline
\end{tabular}\end{center}
The last row allows different representations to choose different gaps, always equal within a representation. A transition describes order of magnitude only.

Let $X$ tend to infinity through integers, put $L=\log X$, and let $\HH$ be a fixed set of $k\ge1$ distinct integers. For fixed $\delta>0$ define
\[
 \mathcal S=\{a\in[X,2X]\cap\mathbb Z:\ P^-(\prod_{h\in\HH}(a+h))>X^\delta\},
\]
where $P^-$ denotes the least prime factor. We only consider $X$ large enough to make all factors positive. For $B\subseteq\mathcal S$ set
\[
 R_B(n;H)=\#\{(a,b)\in B^2:a+b=n,\ 0<b-a\le H\},\qquad
 \lambda=H/L^{2k}.
\]
This is a count of unordered pairs, with the smaller element written first. Write $U_B(H)$ for the number of integers $n$ with $R_B(n;H)>0$. The fixed tuple, $\delta$, the lower density constant and any fixed moment order may affect implicit constants.

\begin{theorem}\label{main}
Suppose $|B|\ge cX/L^k$ for some fixed $c>0$. There exists $C>0$ such that uniformly for $C L^k\le H\le X$ and each fixed integer $j\ge1$,
\begin{align}
 \sum_n R_B(n;H)^j &\asymp_j X(\lambda+\lambda^j),\label{mom}\\
 U_B(H)&\asymp X\min(1,\lambda).\label{support}
\end{align}
In fact $\gg X\min(1,\lambda)$ sums have at least $c'\max(1,\lambda)$ representations for some $c'>0$. The conclusions remain true if one additionally requires $b-a>\theta H$ for some sufficiently small fixed $\theta>0$.
\end{theorem}

\begin{theorem}[Converse at the transition]\label{inverse}
Let $H=\lceil L^{2k}\rceil$. For every $B\subseteq\mathcal S$ and fixed integer $j\ge2$,
\begin{equation}\label{inversebound}
 U_B(H)/X\ll_j (|B|L^k/X)^{1-1/j}.
\end{equation}
Consequently, along any sequence of scales, $U_B(H)\gg X$ if and only if $|B|\gg X/L^k$, with constants uniform along the sequence.
\end{theorem}

Theorems~\ref{main} and~\ref{inverse} concern positive proportions. They give no almost-all result and no assertion about a prescribed sum. The scale $L^{2k}$ comes from counting two translates of a $k$-tuple. To make this count uniform down to logarithmic distances we sieve in the large variable and average the local losses over the small offsets. This use of mean singular factors is related to Gallagher's averaging argument~\cite{Gallagher}. Only upper bounds are needed here. The prime inputs in Section~\ref{apps} enter separately from the moment argument.

\paragraph{Comparison with earlier results.}
Chipeniuk and Hamel~\cite[Theorem 2]{CH} and Cui, Li and Xue~\cite[Theorems 1--2]{CLX} study unrestricted sumsets of dense subsets of primes and Chen primes. Grimmelt and Ter\"av\"ainen~\cite[Theorem 1.1]{GTChen} obtain a power-saving exceptional set for unrestricted sums of two Chen primes. Our conclusions concern the additional restriction $0<b-a\le H$, with much weaker coverage of the possible sums. Pandey~\cite[Theorem 1]{Pandey} uses a density hypothesis for twin members with an ordinary prime as the other summand. Bilokon~\cite[Theorem 3.4]{Bil} already uses convolutions of lower pair members to relate nearby sums. Here we impose the short separation on two lower members and, in Section~\ref{mixed}, require consecutive primes at both gaps. The elementary identities for nearby sums below are included for interpretation. Earlier work on dense sifted sequences includes Ramar\'e and Ruzsa~\cite{RR} and Ramar\'e~\cite{Ram}. For $N=a+b+d$ the pair $a,a+d$ belongs to the Goldbach primes $\PP\cap(N-\PP)$ studied by Akeno~\cite{Ak}. Our positive-proportion statement also localizes the four primes to a polylogarithmic window at $N/2$ and imposes consecutiveness in the ordinary primes on both sides. 

\section{Uniform upper bounds for translated sets}
Let $D=\max\HH-\min\HH$. For distinct integer shifts $\mathcal F$ of size $s$, contained in $[-5X,5X]$, put
\[
 \Delta(\mathcal F)=\prod_{f<g,\ f,g\in\mathcal F}(g-f),\qquad
 W_C(n)=\prod_{p\mid n}(1+C/p)\quad(n\ne0),\qquad W_C(0)=0.
\]
Here $p$ always denotes a prime. For fixed $s$ and for any interval of at most $3X$ consecutive integers $a$, the number with no prime $p\le X^\delta$ dividing any $a+f$ is
\begin{equation}\label{sieve}
 \ll_{s,\delta}\frac{X}{L^s}W_{C_s}(\Delta(\mathcal F)).
\end{equation}
This is the standard upper-bound sieve~\cite{FI}. To detail the uniformity, let $\nu_p$ be the number of distinct residues of the shifts. A local obstruction gives zero. Otherwise the density at squarefree $d$ is $\prod_{p\mid d}\nu_p/p$ with remainder at most $s^{\omega(d)}$, where $\omega$ counts distinct prime factors. The sum of these remainders to level $X^{1/2}$ is $O_s(X^{1/2}(1+L)^s)$ by comparison with the $s$-fold divisor function. Use the combinatorial upper $\beta$-sieve at this level, with squarefree coefficients of absolute value at most one, so the remainders enter with at most the stated absolute sum. Sieve only to $X^\xi$, where $0<\xi<\delta$ is sufficiently small in terms of $s$. The dimension-$s$ upper bound is uniform since $\nu_p\le s$ and the finitely many small primes are harmless. Away from $p\mid\Delta$ and $p\le2s$ the local factor is $1-s/p$. For $p>2s$ dividing $\Delta$ its relative increase is at most $1+2s/p$. Mertens' estimate gives \eqref{sieve}.

For fixed $C>0$ and $r\ge1$ we have
\begin{equation}\label{weight}
 \sum_{|n|\le Y} W_C(n)^r\ll_{C,r}Y\qquad(Y\ge1).
\end{equation}
Indeed choose $C'$ with $(1+C/p)^r\le1+C'/p$. Expand over squarefree divisors and use $\prod_p(1+C'/p^2)<\infty$. For a fixed nonconstant affine integral form in $t$ variables on a box of side $O(H)$ contained in $[-O(H),O(H)]^t$, each value occurs $O(H^{t-1})$ times and has size $O(H)$. Thus by H\"older, the sum of a fixed product of such weights on fixed nonconstant forms over this box is $O(H^t)$. Nonzero constant forms can be included. No independence of forms is required.

\begin{lemma}\label{forms}
Suppose $b_1,\ldots,b_v$ are fixed integral affine forms in $t$ variables $\boldsymbol{h}$ ranging over a subset of $[0,H]^t\cap\mathbb Z^t$, $1\le H\le X$. Restrict to parameters where all $kv$ shifts in $\bigcup_i(b_i(\boldsymbol h)+\HH)$ are distinct and in $[-5X,5X]$. The total number of $(a,\boldsymbol h)$ with $a$ in an interval of at most $3X$ integers and every $a+b_i(\boldsymbol h)\in\mathcal S$ is $O(XH^t/L^{kv})$.
\end{lemma}
\begin{proof}
Apply \eqref{sieve} for each parameter and bound the weight of the product of differences by the product of their weights. Every difference is an affine form. Identically zero differences leave an empty parameter set. The preceding mean bound proves the claim, with constants allowed to depend on the fixed forms and on $v,t$.
\end{proof}

\section{Moments, support and the converse}
\begin{proof}
We prove Theorem~\ref{main}. The upper estimates hold for every subset of $\mathcal S$. In expanding $R_B(n;H)^j$, fix the parity $e\in\{0,1\}$ of $n$ and write $n=2m+e$. All representations have endpoints
\[
 m-u,\quad m+u+e,\qquad 0<2u+e\le H,\quad u\ge0.
\]
Given a list of $j$ parameters $u$, inspect it in order. Retain a parameter if $u>D$ and it has distance greater than $D$ from every parameter already retained. For $t\ge1$ retained parameters there are only $O_{j,D}(1)$ possibilities for the other entries once the retained entries and their indices are specified. Dropping the discarded constraints only enlarges the count. The $2t$ endpoint shifts at the retained parameters have mutual distances greater than $D$, so Lemma~\ref{forms} bounds the contribution by $O_j(XH^t/L^{2kt})$. If $t=0$, there are boundedly many lists and we can bound their contribution by $O(X/L^k)$ by keeping just one endpoint. Hence for $H\ge L^k$,
\begin{equation}\label{momentupper}
 \sum_n R_B(n;H)^j\ll_j X/L^k+X\sum_{t=1}^j\lambda^t\ll_j X(\lambda+\lambda^j).
\end{equation}
The first inequality also holds for $1\le H\le X$.

For the lower first moment partition $[X,2X]$ into at most $3X/H$ intervals of diameter at most $H$. Pairs within parts and Cauchy--Schwarz give
\[
 \sum_n R_B(n;H)\ge \tfrac12\big(H|B|^2/(3X)-|B|\big)\gg_c X\lambda
\]
for $H\ge C L^k$ with $C$ large enough. The first bound in \eqref{momentupper} with $j=1$ at width $\theta H$ removes at most $O(X/L^k+\theta X\lambda)$ pairs. For example the lower bound has coefficient $A_0=c^2/12$ for $C\ge6/c$. With $K$ the upper bound constant, take $\theta\le A_0/(4K)$ and $C\ge\max(6/c,4K/A_0)$. The first moment lower bound survives. Since the counts are integers and there are at most $2X+1$ sums, the first moment and H\"older give both lower bounds in \eqref{mom}. Cauchy--Schwarz with $j=2$ gives the lower bound in \eqref{support}, and the upper bound follows by the first moment and the size of the sum interval. When $\lambda\ge1$, discard sums with count below $c'\lambda$ before Cauchy--Schwarz, taking $c'$ sufficiently small. For $\lambda<1$ each occupied sum already counts at least one pair.
\end{proof}

\paragraph{Proof of Theorem~\ref{inverse}.}
Let $D_H(a)=\#\{1\le h\le H:a+h\in\mathcal S\}$. We claim that
\[
 \sum_{a\in\mathcal S} D_H(a)^j\ll_j X L^{-k}(1+H/L^k)^j.
\]
Keep the shift zero and select a separated sublist of the $j$ increments as above. With $t$ retained nonzero increments, Lemma~\ref{forms} gives $O_j(XH^t/L^{k(t+1)})$, including $t=0$ by \eqref{sieve}. Summing proves the claim. Now
\[
 U_B(H)\le\sum_{a\in B}D_H(a)\le |B|^{1-1/j}\Big(\sum_{a\in\mathcal S}D_H(a)^j\Big)^{1/j}.
\]
Substitute $H=\lceil L^{2k}\rceil$ to obtain \eqref{inversebound}. \hfill$\square$

In particular $U_B(H)\ge\alpha X$ at the transition forces $|B|\gg_j\alpha^{j/(j-1)}X/L^k$ for each fixed $j\ge2$. The constants need not be uniform in $j$.

\section{Two equal prime gaps near the centre}\label{apps}
If $a<b$, $d>0$, and $a,b,a+d,b+d$ are prime and $n=a+b$, the four corners give
\begin{equation}\label{rectangle}
 \begin{aligned}
 n&=a+b,\\
 n+d&=(a+d)+b=a+(b+d),\\
 n+2d&=(a+d)+(b+d).
 \end{aligned}
\end{equation}
We call this a rectangle of step $d$. For the reflections $R_s(x)=s-x$ the composition $R_{n+d}R_n$ is translation by $d$. Thus both $a$ and $b$ are common prime summands of $n$ and $n+d$. If $b-a>d$ the four primes are distinct. For a given $n$ the unordered base pairs are disjoint, since either base determines its partner. In particular, at fixed $n,d$, $r_0$ rectangles with different base pairs give at least $2r_0$ common summands.

\subsection{Step two and the density needed for it}
Let $B_2(X)=\{p\in[X,2X]: p,p+2\in\PP\}$. Taking $\HH=\{0,2\}$, $\delta=1/20$ and $H=\lceil L^4\rceil$ gives
\begin{equation}\label{twin}
 U_{B_2(X)}(H)\gg X\quad\Longleftrightarrow\quad
 |B_2(X)|\gg X/L^2.
\end{equation}
Indeed this is Theorem~\ref{inverse}. For large $X$ all bases are $5\bmod 6$, so distinct bases are separated by at least six. All sums are $4\bmod 6$. A positive proportion refers to the entire range of possible sums and does not mean every residue class is represented. The right side of \eqref{twin} is stronger than mere infinitude of twin primes. Neither side is proved here.

There is an unconditional variant. Let $B_C(X)$ consist of primes $p\in[X,2X]$ for which $p+2$ is prime or a product of two primes each exceeding $p^{1/10}$. Green and Tao~\cite[Theorem 6.1 and footnote 3]{GT} state a dyadic Chen theorem with the stronger exponent $3/11$. We use only $|B_C(X)|\gg X/L^2$. For an alternative justification of this weaker input, apply Lewulis~\cite[Theorem 1.3]{Lew} with modulus one and $x=2X$. Removing higher prime powers costs $O(\sqrt X\log^2 X)$ in the weighted sum. The remaining weights are at most $\log(2X)$ and the lower cutoff $(2X)^{1/8}$ exceeds $p^{1/10}$. Theorem~\ref{main} applies with the same two shifts. Thus $\gg X$ even integers are sums of two such primes within distance $\lceil L^4\rceil$ of one another. For $L^4\le H\le X$ one obtains $\gg H/L^4$ representations for each of $\gg X$ sums. In this version the two upper entries of \eqref{rectangle} can be semiprimes, so the displayed shifted decompositions can involve composite summands.

\subsection{A fully prime rectangle with an unspecified bounded step}
\begin{corollary}\label{gap}
For every sufficiently large $X$ there is an even $d=d_X$, $2\le d\le246$, with the following property for every $L^{100}\le H\le X$. At least $c_1 X$ even integers $n\in[2X,4X]$ have at least $c_2 H/L^{100}$ distinct representations $n=a+b$, $X\le a<b\le2X$, $d<b-a\le H$, such that each of $(a,a+d)$ and $(b,b+d)$ is a pair of consecutive primes. The constants $c_1,c_2>0$ are absolute. Consequently one fixed $d$ works along an unbounded sequence of scales. In particular with $H=L^{101}$ the number of common summands grows without bound and all four primes are within $H/2+246$ of $n/2$.
\end{corollary}

\begin{proof}
We give details of the quantitative input, since the bare assertion of infinitely many bounded gaps does not imply a density bound. Take the admissible 50-tuple $\HH$ of diameter 246 in Figure 1 of Polymath~\cite{Poly}. Translate the tuple so that its smallest shift is zero. The construction proving Theorem 3.2(i) there supplies $\gg X/L^{50}$ integers $t\in[X,2X]$ for which every $t+h$, $h\in\HH$, has least prime factor exceeding $X^\delta$ for a fixed $\delta>0$ and at least two are prime. Here is the extraction of this statement from the weights.

\paragraph{Obtaining strict excess.}
Here and below the references in this paragraph are to \cite{Poly}. Take the distribution parameter $\sigma=0.4999$ and $\epsilon=1/25$. Put $s_\pm=(1\pm\epsilon)\sigma/2$, $D_i=\{t_{-i}\ge0:\sum_{j\ne i}t_j<s_-\}$ and $T_iF=\int_0^\infty F\,dt_i$. By Theorem 3.13(i) and the scaling in Theorem 3.12, the supremum of the quotient $\sum_i\|1_{D_i}T_iF\|_2^2/\|F\|_2^2$ on the nonnegative simplex $\sum t_j<s_+$ exceeds
\[
 (\sigma/2)\,4.0043=1.000874785.
\]
Indeed the numerator scales with one more power of length than the denominator. We use this published variational bound as an input. Choose a real $F$ with quotient greater than one, a finite sum of smooth tensors each with sum of support endpoints strictly below $s_+$. Such sums are dense by approximation on interior boxes, and $\|T_i F\|_2\le\sqrt{s_+}\|F\|_2$. Similarly approximate $1_{D_i}T_iF$ by finite smooth tensors $G_i$ with sums of support endpoints below $s_-$.

Replace each tensor factor $g_j$ by $\lambda_{f_j}(t+h_j)$, with $f_j(u)=\int_u^\infty g_j(v)\,dv$ and $\lambda_f(v)=\sum_{q\mid v}\mu(q) f(\log q/L)$, extending linearly to define $A(F)$. Define $A_i(G_i)$ omitting coordinate $i$. For $\nu=A(F)^2$, Theorem 3.6(i) gives the ordinary coefficient $\alpha=\|F\|_2^2$ since $2s_+<1$. On $t+h_i$ prime, (20) gives $A(F)=A_i(T_i F)$. Use $A(F)^2\ge 2A(F)A_i(G_i)-A_i(G_i)^2$ there. The support sums in the cross term and square are strictly below $s_++s_-=\sigma$ and $2s_-<\sigma$, respectively. Thus Theorems 2.3 and 3.5(i) give as lower prime coefficient
\[
 \beta_i=2\langle T_iF,G_i\rangle-\|G_i\|_2^2
 =\|1_{D_i}T_iF\|_2^2-\|1_{D_i}T_iF-G_i\|_2^2.
\]
Take $G_i=0$ for zero targets and approximate the others closely enough that $\beta_i\ge0$ and $\eta=\sum_i\beta_i-\alpha>0$. These comparisons use the same weight for every tested prime. They bypass any estimate of derivatives on overlapping smooth cutoffs in Section 5.3.

\paragraph{Removing the weights.}

Use $w=\log\log\log X$ and $W=\prod_{p\le w}p$ throughout this application, as in \cite{Poly}. Fix the approximating tensors and their positive excess before choosing the roughness exponent. Only then let $X$ grow. In the notation of \cite[Lemma 3.4, Section 5.3]{Poly}, put $k=50$, $m=1$, $B_0=(\varphi(W)/W)L$. The nonnegative weights $\nu$ of form (18) satisfy, in each permitted class $b\bmod W$,
\[
 \sum_{\substack{X\le t\le2X\\t\equiv b\bmod W}}
 \nu(t)\left(\sum_{h\in\HH}\frac{\vartheta(t+h)}{\log(3X)}-1\right)
 \gg B_0^{-k}X/W,
\]
where $\vartheta(p)=\log p$ on primes and zero elsewhere. Indeed, with $M_0=B_0^{-k}X/W$, one has $B_0^{1-k}X/\varphi(W)=LM_0$. Thus (13)--(15) give a lower bound
\[
 M_0\left((\sum_i\beta_i-o(1))L/\log(3X)-\alpha-o(1)\right)\ge\eta M_0/2.
\]
 The upper bound for the absolute bracket is $k+1$. Expanding the square in (18), using $2|uv|\le u^2+v^2$ and applying their Proposition 4.2, equation (49), to each squared product shows that removing $t$ with any least factor $\le X^\delta$ costs $O(\delta B_0^{-k}X/W)$. The constants are uniform in permitted classes as in their estimates. With $C_*$ the implied constant choose $0<\delta<1/500$ so that $(k+1)C_*\delta<\eta/4$. The ordinary progression count has uniform remainder $O(1)$ and the prime discrepancy uses a supremum over unit classes, as in the proofs around (42) and (46). On the retained support the divisor weights are bounded in terms of $\delta$ and the fixed functions since each argument has at most $2/\delta$ prime factors counted with multiplicity, giving $|\lambda_f|\le 2^{2/\delta}\|f\|_\infty$. A positive bracket requires at least two primes. Finally the number of permitted classes is
\[
 W\prod_{p\mid W}(1-|\HH\bmod p|/p)\asymp W(\varphi(W)/W)^k
\]
by admissibility and convergence of the normalized product. Summing over classes gives the claimed lower count. This spells out the positivity test of Lemma 3.4, rather than relying on the wording of Remark 4.3 alone.

Discard $t>2X-246$. Also discard $t$ with a prime $t+j$ for any $0\le j\le246$ outside $\HH$. By \eqref{sieve} for each of the fixed enlarged tuples, this costs $O(X/L^{51})$. In every remaining cluster select the first two primes. They are consecutive in the full sequence of primes. By pigeonholing their offsets there is a fixed pair $h_i<h_j$ for this $X$ occurring $\gg X/L^{50}$ times. Take $B$ to be the smaller primes $a=t+h_i$ from that class and $d=h_j-h_i$. Then $B$ is supported on the sifted tuple $\HH-h_i$. There are only finitely many choices, so the constants can be taken uniform. Apply Theorem~\ref{main} with $k=50$ and the extra separation $b-a>\theta H$. The latter exceeds $d$ for sufficiently large $X$. Equation \eqref{rectangle} proves the claim.
\end{proof}

The exponent 100 reflects the use of all fifty rough shifts. It is a sufficient scale, not an optimality claim for pairs of primes. The value of $d$ is not controlled by the pigeonhole step, so Corollary~\ref{gap} does not establish either side of \eqref{twin}.

\section{Allowing several equal-gap choices}\label{mixed}
For a positive even integer $d$ write $P_d$ for the primes $p$ such that $p$ and its next prime $p+d$ both belong to $[X,2X]$. Take $B_d\subseteq P_d$. For a nonempty set $\mathcal D$ of $J$ even steps in $[2,AL]$, with $A$ fixed, define
\[
 Q_\ell(n;H)=\sum_{d\in\mathcal D}\#\{(a,b)\in B_d^2:a+b+\ell d=n,\ d<b-a\le H\},\quad \ell\in\{0,1\}.
\]
For either fixed choice write $Q=Q_\ell$, $\mu=JH/L^4$ and $V(H)=\#\{n:Q(n;H)>0\}$. At $\ell=1$ all four primes are symmetric about $n/2$ and within $(H+AL)/2$ of it. In this case $a,a+d$ are consecutive ordinary primes which belong to $\PP\cap(n-\PP)$, and their reflected partners are consecutive too. Both gaps in a representation must agree. Different representations may use different steps. Assume the following uniform condition on the family as $X$ varies:
\begin{equation}\label{reg}
 \sum_{d\in\mathcal D} W_1(d)^r\ll_r J\qquad\text{for every fixed integer }r\ge1.
\end{equation}
It holds for any $J\gg L$ by \eqref{weight}, or when $W_1(d)$ is bounded throughout the family. In particular it holds for any singleton of fixed step.

\begin{theorem}[A range of transition scales]\label{multi}
Under \eqref{reg}, suppose that $\sum_d |B_d|\ge cJX/L^2$. Uniformly for $CL^2\le H\le X$, with $C$ sufficiently large, and for each fixed integer $j\ge1$,
\[
 \sum_n Q(n;H)^j\asymp_j X(\mu+\mu^j),\qquad V(H)\asymp X\min(1,\mu).
\]
At least $\gg X\min(1,\mu)$ sums have $\gg\max(1,\mu)$ representations. One may impose $b-a>\theta H$ for sufficiently small fixed $\theta>0$. Conversely, without the lower bound on the bases, at $H=\lceil L^4/J\rceil$ one has for each fixed $j\ge2$
\[
 V(H)/X\ll_j\left(\frac{L^2}{JX}\sum_d |B_d|\right)^{1-1/j}.
\]
Constants may depend on $A$, the bounds in \eqref{reg}, and, for lower bounds, $c$.
\end{theorem}

\begin{proof}
We first give the upper moment bound for $\ell=0$, including all collisions. Put $T=\lceil AL\rceil$. Sums are even, say $2m$, with base primes $m-u,m+u$, $u>0$. A given $u$ determines $d$ uniquely, since the next prime after $m-u$ is unique. For an ordered list of $j$ representations, sort the $r$ distinct radii in decreasing order, keeping the multiplicities and ordering as one of $O_j(1)$ patterns. Break this ordered list into $t$ groups at successive gaps larger than $T$. In each group let $u_i$ be its largest radius. All other radii in it are $u_i-z$, with distinct integers $1\le z\le jT$.

For each largest radius keep the four shifts
\[
 -u_i,\quad -u_i+d_i,\quad u_i,\quad u_i+d_i.
\]
For each other radius keep just $u_i-z$, the positive base shift. These $s=4t+(r-t)$ shifts are distinct. Within a nonsingleton group the prime $m-u_i+z$ forces $d_i\le z$ by consecutiveness. Hence $-u_i+d_i\le -u_i+z<0$, separated from every positive shift. A singleton has four distinct entries by $d_i<2u_i$. Between two groups every radius in the outer group exceeds each inner radius by more than $T$. Its retained positive shifts lie to the right of all the inner shifts, and its retained negative shifts lie to their left. This also covers an inner singleton whose translated left base crosses the centre, since $-u_i+d_i<u_i$. The discarded steps cost no counting factor, since $m$ and the full list of radii recover them uniquely.

Apply \eqref{sieve} with, say, roughness exponent $1/4$. For fixed steps of the largest radii, differences involving an $u_i$ have a nonzero coefficient in some such variable and size $O_j(H)$ when $H\ge T$. Their weight moments are bounded on average over the $u_i$ box by \eqref{weight}, uniformly in all smaller variables. Differences independent of the $u_i$ but involving a $z$ have size $O_j(T)$ and the same argument applies on the $z$ box. The only remaining differences up to sign are $d_i$. By H\"older on the product of these boxes and $\mathcal D^t$, all fixed products have bounded mean by \eqref{reg}, since $W_C\le W_1^{\lceil C\rceil}$ for $C\ge1$. We may enlarge the parameter set after applying the sieve on distinct shifts. Each pattern contributes at most
\[
 \ll_j \frac{X H^t T^{r-t} J^t}{L^{4t+r-t}}\ll_j X\mu^t.
\]
Summing over $1\le t\le r\le j$ proves the upper bound. In particular close radii do not incur an extra factor of $L$.

For $\ell=1$, shifting each sum separately could lose a factor $J$. Instead use a graph on the distinct positive radii about $m=n/2$. Each representation is an edge joining $u=m-a$ to $v=m-a-d$, with $u>v>0$ and $u+v=b-a\le H$. Its primes have shifts $\pm u,\pm v$. Conversely the edge and $m$ determine the representation. In an ordered $j$-tuple of edges let $s$ be the number of vertices and $t$ the number of connected components, so $2t\le s\le 2j$ and $1\le t\le j$. There are only $O_j(1)$ incidence patterns including repeated edges. In each component keep one edge described by its larger radius $u_i$ and length $d_i\in\mathcal D$. Describe the other vertices by their signed offsets from $u_i$, each of absolute value at most $jT$ by connectivity. No choices of further lengths are needed. The $2s$ shifts are distinct. Differences involving a free $u_i$ are averaged on scale $H$, differences involving only offsets and lengths on scale $T$ whenever an offset occurs. The only remaining absolute differences are $d_i$. Using the same H\"older argument gives the bound per pattern
\[
 \ll_j \frac{XH^t J^t T^{s-2t}}{L^{2s}}
 \ll_j X\mu^t L^{-(s-2t)}\le X\mu^t.
\]
This proves the upper moment bound for the symmetric centre as well. The first moment summed over all $n$ is identical in the two cases.

Write $M=\sum_d|B_d|$. Partitioning as in Theorem~\ref{main} and summing first over steps gives at least
\[
 \frac{H}{6X}\sum_d |B_d|^2-M/2\ge \frac{HM^2}{6XJ}-M/2
\]
pairs before excluding short distances. For a fixed $d$ each base has at most one larger base within distance $d$, as the prime following it is at distance $d$. Thus at most $M$ further pairs are lost. Taking $C$ large leaves $\gg_c X\mu$. The upper first moment just proved at $\theta H\ge T$ removes $O(\theta X\mu)$ more. The moment lower bounds and both support assertions now follow as in Theorem~\ref{main}.

For the converse write $D_d(a)=\#\{b\in P_d:0<b-a\le H\}$. For fixed $d$, keep the offset zero and greedily retain a new increment unless it differs from a retained one by $0$ or $\pm d$. Each discarded increment has $O_j(1)$ choices. With $q$ retained positive increments the $2(q+1)$ shifts are distinct. The only constant differences are $\pm d$, and every other difference has size $O(H)$ and a nonzero increment coefficient. Applying \eqref{sieve}, \eqref{weight} and \eqref{reg} as above gives
\[
 \sum_d\sum_{a\in P_d}D_d(a)^j\ll_j \frac{JX}{L^2}\sum_{q=0}^j(H/L^2)^q.
\]
H\"older over the $M$ selected pairs $(d,a)$ bounds $V(H)$ by $M^{1-1/j}$ times the $j$th root of this expression. Here $H/L^2\gg L$ and $JH/L^4\asymp1$ at the stated transition. This proves the converse.
\end{proof}

\begin{corollary}\label{many}
There are absolute $0<c_0<A$ and sets $\mathcal G_X\subset[c_0L,AL]$ of $\gg L$ even steps such that Theorem~\ref{multi} applies to every nonempty subset $\mathcal D\subseteq\mathcal G_X$ with $B_d=P_d$, uniformly. In particular one step chosen before $H$ suffices at $L^4$. For $L^4\le H\le X$ at least $\gg X$ sums each admit $\gg L$ different steps, each with $\gg H/L^4$ representations. Allowing the full set gives transition $H\asymp L^3$, also for the family of all positive even steps at most $AL$.
\end{corollary}
\begin{proof}
The prime number theorem gives $(1+o(1))X/L$ consecutive pairs in the interval. Their gaps sum to at most $X$, so taking $A=4$ loses at most $X/(4L)$ pairs above $AL$. By \eqref{sieve}, $|P_d|\ll XW_{C_2}(d)/L^2$. Summing with \eqref{weight} for $d<c_0L$ loses $O(c_0 X/L)$, and for $d\le AL$ with $W_1(d)>K$ loses $O_A(X/(KL))$ by bounding the indicator by $W_1(d)/K$. Fix $c_0$ small and $K$ large. Removing steps with $|P_d|<\eta X/L^2$ costs at most $A\eta X/L$. For small fixed $\eta$ there remain $\gg X/L$ pairs, with $O_K(X/L^2)$ per step. This gives the asserted set, independently of $H$. Apply Theorem~\ref{multi}. For each choice of centre separately, sum the singleton popularity bounds over $\mathcal G_X$ to get $\gg XL$ incidences $(n,d)$. Each sum has $O(L)$ possible steps, so discarding sums with fewer than a sufficiently small constant times $L$ steps leaves $\gg X$ sums. The full family up to $AL$ satisfies \eqref{reg} and contains $\mathcal G_X$.
\end{proof}
The shorter windows in Corollary~\ref{many} allow gaps of logarithmic size. They do not improve the exponent in Corollary~\ref{gap} with its absolute bound on the gap.

\appendix
\section{A conditional route to shorter windows with bounded step}\label{trans}
We isolate a sufficient hypothesis that can be tested on other sieve constructions. A related method of discarding small factors for multidimensional weights occurs in \cite{MayShort}. The formulation here uses a single local divisibility contrast, as in \cite[Appendix B]{SY}.

Let $\HH$ be fixed and admissible, $w\to\infty$, $w\le\log\log X$, $W=\prod_{p\le w}p$. Restrict $n\in[X,2X]$ to the union $\mathcal A$ of classes with every $n+h_i$ coprime to $W$. For $w<p\le X^\zeta$ with $\zeta>0$ fixed, label $p$ by $0$ (absent) or by one of $1,\ldots,k$. A root $r$ is an assignment of these labels. Define
\[
 U_{p,i}(n)=\frac{1-p1_{p\mid n+h_i}}{p-1},\quad
 M=\prod_{w<p\le X^\zeta}(1+k/(p-1)),\quad
 A(n)=M^{-1}\sum_r y_r\prod_{p:r_p\ne0} U_{p,r_p}(n).
\]
Assume real $|y_r|\le C$, vanishing unless $\prod_{r_p\ne0}p\le X^a$ for a fixed $0<a<1/2$. For all sufficiently small $\log p/L$ assume
\begin{equation}\label{lip}
 |y_{r,p=i}-y_{r,p=0}|\le C\log p/L,
\end{equation}
where other labels are identical and zeros outside the support are included. This holds for bounded smooth profiles of finitely many band totals with bounded derivatives in the lowest band and smooth extension by zero at the outer cutoff. The totals are sums of $\log p/L$ for each label in each fixed band.

\begin{lemma}[Small-factor loss]\label{loss}
For each sufficiently small fixed $\delta>0$ one has
\[
 \sum_{\substack{n\in\mathcal A\\P^-(\prod_i(n+h_i))\le X^\delta}} A(n)^2
 \ll (\delta^2+o_{X\to\infty}(1))\,X/L^k.
\]
The implicit constant is independent of $\delta$.
\end{lemma}
\begin{proof}
Fix an allowed class modulo $W$ and impose $p\mid n+h_i$ for $w<p\le X^\delta$, with $\delta<\zeta$ and $2a+\delta<1$. For large $X$ the shifts are distinct modulo every such $p$. Group the sum by labels away from $p$. The coefficient on this progression becomes
\[
 z_r=y_{r,p=0}-y_{r,p=i}+\frac{1}{p-1}\sum_{j\ne i} y_{r,p=j},\qquad
 |z_r|\ll \log p/L+1/p.
\]
For each remaining prime $q$ the complete mean of $U_{q,j}$ is zero. The mean of $U_{q,j}U_{q,l}$ is $1/(q-1)$ if $j=l$ and $-1/(q-1)^2$ otherwise. Thus the sum of absolute values of all local Gram matrix entries, including the absent label, is
\[
 1+k/(q-1)+k(k-1)/(q-1)^2.
\]
The product over $q\ne p$ is $O_k(M)$. The Chinese remainder theorem therefore bounds the complete-average contribution to the sum of $A^2$ in this progression by
\[
 \ll \frac{X}{WpM}(\log p/L+1/p)^2.
\]
For clarity, each root remaining after conditioning has product at most $X^a$, hence there are at most $\sum_{m\le X^a} k^{\omega(m)}\le X^{a+o(1)}$ such roots. Expanding each product of contrasts into divisibility indicators costs at most $3^{\omega(m)}=X^{o(1)}$ in absolute coefficient sum. For each pair of terms the congruences are inconsistent or specify one progression with counting error at most one. Thus the total interval error for this $p,i$ and class is $O(X^{2a+o(1)})$, uniformly. No distribution theorem for primes is used in this estimate.

Summing the errors over all $p,i$ and classes costs at most $X^{2a+\delta+o(1)}$. Partial summation from the Chebyshev bound gives $\sum_{p\le X^\delta}(\log p)^2/p\ll (\delta L)^2$, and $\sum_{p>w}p^{-3}=o(1)$. Finally $M\asymp ((\varphi(W)/W)L)^k$ by Mertens' theorem and there are $\asymp W(\varphi(W)/W)^k$ classes. The union bound proves the lemma.
\end{proof}

\paragraph{Discontinuous profiles.}
The loss is still $o_{\delta\downarrow0}(1)X/L^k$ in the iterated sense (first take a limsup in $X$) for the following larger class. Record in each coordinate the sum of logarithmic sizes $t_p=\log p/L$ below a fixed threshold $u_0\in(0,\zeta)$ and the sorted list of individual sizes above it. Take a fixed bounded function of these data supported on total size $\le a$, with discontinuities of Lebesgue measure zero on each stratum of fixed list lengths. In particular the outer boundary may be sharp.

To prove this, put the product probability law on labels that assigns weights $1$ to absence and $1/(p-1)$ to each other label, normalized locally. Write $\mathbb E_X$ for expectation. For any uniformly bounded difference array $e$ supported on products $\le X^{a'}$, $a<a'<1/2$, the complete-average computation without conditioning gives
\begin{equation}\label{approx}
 \sum_{n\in\mathcal A} A_e(n)^2\ll (\mathbb E_X |e|^2+o(1)) X/L^k.
\end{equation}
Indeed the diagonal sum before dividing by $M^2$ is $M\mathbb E_X |e|^2$. The absolute off-diagonal sum is $O(M\sum_{p>w}p^{-2})$ by the same local products. The interval error is $X^{2a'+o(1)}$ after summing classes.

Under this law the recorded data converge to those for $k$ independent Poisson processes on $(0,\zeta]$ of intensity $dt/t$. On any fixed $[b,\zeta]$, $b>0$, the Laplace functional for nonnegative continuous tests $f_i$ has logarithm
\[
 \sum_{X^b\le p\le X^\zeta}\sum_i\frac{e^{-f_i(t_p)}-1}{p-1+k}+o(1)
 \longrightarrow \sum_i\int_b^\zeta(e^{-f_i(t)}-1)\frac{dt}{t}
\]
by Mertens' theorem and the summable quadratic error on that range. Sorting and splitting at $u_0$ are continuous off ties and boundary points of probability zero. The expected omitted total below $b$ is $O_k(b)+o(1)$ by partial summation, giving the asserted convergence by truncation. The limiting small total per coordinate is absolutely continuous: conditional on at least one point in $(b,u_0)$ it has an absolutely continuous component of full conditional mass, by conditioning on the number there and using independence below $b$. The excluded probability is $b/u_0\to0$. The sorted larger points likewise have a density on each stratum.

Only finitely many strata meet the support. Approximate the fixed profile in limiting mean square to arbitrary accuracy by bounded smooth functions on those strata supported on total size $<a'$, using the margin $a'-a$. The approximants can have bounded first derivatives and satisfy \eqref{lip} since adding a sufficiently small prime changes only one small total. For each fixed approximation the mean square error converges by the null-discontinuity condition. Apply \eqref{approx} to the difference and Lemma~\ref{loss} to the approximation, using $(x+y)^2\le2x^2+2y^2$. Take the limits in $X$, then $\delta$, then the approximation error. This argument never requires a prime-weighted continuity theorem.
 
\paragraph{Exact hypothesis needed.} On the scales under consideration suppose that for one such family of coefficients and some fixed $\eta>0$,
\begin{equation}\label{excess}
 \sum_{n\in\mathcal A} A(n)^2\left(\sum_i 1_{\PP}(n+h_i)-1\right)\ge \eta X/L^k.
\end{equation}
By Lemma~\ref{loss}, or the iterated limit above for discontinuous profiles, choose a fixed $\delta$ for which the removed mass is below $\eta X/(2kL^k)$ for all large $X$. Since the absolute bracket is at most $k$, this leaves at least half the excess on rough tuples. There $|A|\ll_{k,C,\delta}1$: in the absolute root expansion the local sum at an unhit prime is exactly $1+k/(p-1)$, and at a hit prime it is at most twice that. At most $2k/\delta$ primes hit. Consequently $\gg X/L^k$ rough tuples have two primes. After translating the tuple to minimum zero, the removal and selection argument in Corollary~\ref{gap} gives its conclusion with diameter $\max\HH-\min\HH$ and exponent $2k$ on the same scales (bounded endpoint losses are harmless).

For $k=37$ the exponent would be 74 under the displayed excess and profile hypotheses. We give no verification of these hypotheses for a specific 37-tuple. Neither the general moment estimates nor the 50-shift application requires this specialization.
\clearpage
\section{Finite checks}
The accompanying program \texttt{check.py} counts $R_B$ using the sorted bases and verifies small instances independently by exhaustive pairing. It uses $[X,2X)$ and $H=\lceil(\log X)^4\rceil$ in the following table. The end point $2X$ is composite here. The last column counts distinct sums for actual twins as a fraction of the integers $4\bmod 6$ in $[2X,4X)$.
\begin{center}
\begin{tabular}{rrrrrr}\hline
$X$ & $H$ & Twin bases & Twin sums & Chen sums & Fraction\\\hline
$10^4$ & 7,197 & 137 & 2,714 & 8,615 & 0.814\\
$10^5$ & 17,569 & 936 & 30,931 & 33,163 & 0.928\\
$10^6$ & 36,431 & 6,702 & 320,720 & 333,101 & 0.962\\\hline
\end{tabular}
\end{center}
The fraction only concerns twins. In the first row $3^{10}>2X$, so a factor 3 is allowed for $p+2$ in the Chen sample. Of the 479 such bases, 106 are $1\bmod 6$.

At $X=10^6$ the maximum occurs, for example, at $2{,}517{,}898$ with 26 base pairs. One of these pairs is $(1{,}240{,}859,1{,}277{,}039)$. Both entries and both entries increased by two are prime. The 26 pairs certify 52 distinct common prime summands for this sum and the next even sum. The data do not test the asymptotic scale $L^{100}$ and do not prove a uniform lower bound for twins.

\paragraph{Variable gaps.} For illustration \texttt{mixed.py} takes all observed steps in $[L/2,3L]$ with both primes in $[X,2X)$ and uses $H=\lceil L^4/J\rceil$. It counts only pairs with $d<b-a\le H$. The sample band is illustrative and does not identify the constants of Corollary~\ref{many}. The last two columns count distinct lower sums and symmetric sums separately. Their supports need not coincide. The observed counts of consecutive pairs per gap range from 7 to 226, 36 to 1515 and 403 to 7136 in the three rows.
\begin{center}
\begin{tabular}{rrrrrr}\hline
$X$ & $J$ & $H$ & Rectangles & Lower sums & Symmetric sums\\\hline
$10^4$ & 11 & 655 & 5,441 & 4,072 & 3,682\\
$10^5$ & 15 & 1,172 & 55,360 & 42,387 & 37,223\\
$10^6$ & 17 & 2,143 & 373,745 & 309,667 & 265,394\\\hline
\end{tabular}
\end{center}
\paragraph{Limitations.} The analytic argument uses upper bounds for correlations and a separate lower bound for the number of bases. No lower bound for the number of actual twin bases follows from the upper sieve.
\paragraph{Use of AI.} All core mathematical ideas, the choice of problems, the principal claims and the overall research design are the author's own. OpenAI Codex (GPT-6.3 Astra, accessed through the Codex application, December 2026) was used only as an auxiliary aid for parts of the derivations and for literature and novelty searches. All AI-assisted derivations, computations and references were checked and verified by the author, who understands every statement in the manuscript and takes full responsibility for its content.
\paragraph{Funding.} This research received no funding.
\paragraph{Competing interests.} The author declares no competing interests.
\paragraph{Data availability.} The mathematical arguments are given in the text. Supporting computational material is supplied separately.

\end{document}